\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=.93in,bottom=.96in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An Exponential Price for Multiparty Coin Flipping},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\negl}{\operatorname{negl}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\title{\bfseries\fontsize{17}{20}\selectfont An Exponential Price for\\Multiparty Coin Flipping}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\begin{abstract}
How much must the constant in an $O(1/r)$ bias guarantee grow with
the number $n$ of parties in an $r$-round coin flip?
In synchronous broadcast without setup, a bound $F(n)/r$ uniform
in the round count requires $F(n)=\Omega(2^{2n/35})$ against static
rushing coalitions of up to $n-1$ parties. In particular, for
$n\ge(7/2)\log_2 r+5$, polynomial-time deviations force bias
$\Omega(r^{-4/5})$. Zhou gives an upper bound
$O(n^3 2^n/r)$ under cryptographic assumptions when $2^n$ is
polynomial in the security parameter. Our bound uses a sequence
with $r<2^n$ and leaves the optimal exponential rate open.

We average the outputs that would remain after different sets
of parties stop sending. A fractional moment estimate controls
changes of two such averages. Sampling a round according to the
variation of one average lets us test the other at that round.
A sampled version gives bias $\Omega_\alpha(1/\sqrt r)$ for
$n\ge r^\alpha$ and every fixed $\alpha>0$.
\end{abstract}

\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
Guy Zyskind directed a study of open problems in secure computation
with OpenAI's Codex. He selected multiparty coin flipping for further
investigation and asked for a formal proof. The question about
exponential dependence on the number of parties comes from Zhou.

OpenAI's GPT-6.3 Astra developed the fractional moment argument.
Separate model runs examined the proof and developed the two-block
method. Codex contributed the variation sampler and wrote the paper.
Anthropic's Claude Fable~5.2 formalized the broadcast model,
interactive deviations, moments, stopped paths and sampling in Lean.
Codex formalized the explicit scalar bound, uniform selection and
asymptotic rates and checked the combined proof.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

Can $n$ parties flip a coin in $r$ rounds with bias at most a
polynomial in $n$ divided by $r$, even if all but one collude?
Cleve proved a lower bound of order $1/r$ without an honest
majority~\cite{Cleve}. Zhou obtained a protocol with bias
$O(n^3 2^n/r)$ up to negligible terms under constant-round oblivious
transfer and a constant-round passive computation assumption, with
$2^n$ polynomial in the security parameter~\cite[Theorem~1]{Zhou}.
More precisely, Zhou uses $O(n^3T)$ rounds and obtains bias
$O(2^n/T)$ up to a negligible term.
The bound is optimal in $r$ for each fixed $n$. Zhou asks whether
the exponential dependence on $n$ is necessary~\cite[Section~11]{Zhou}.

We prove that it is necessary for a guarantee uniform over round
counts. We use round counts below $2^n$, where the upper bound
can exceed one. The argument does not settle the dependence on $n$
under a promise that $r\ge 2^n$. All logarithms below have base two. We use synchronous
authenticated broadcast, independent private coins and no correlated
setup. A static rushing adversary may corrupt up to $n-1$ parties.
Honest parties must output a bit even after omissions and must agree
except with negligible probability. The public parameters $n,r$ are
polynomially bounded in the security parameter $\lambda$.
The protocol is public and uniform, with polynomial running time
and independent tapes of fair bits. We measure bias at an honest
party. The deviations we construct either follow the protocol or
permanently suppress selected broadcasts from a cutoff onward.

\begin{theorem}\label{main}
Suppose $r$ tends to infinity. A common upper bound $e$ on absolute
bias from $1/2$ in honest execution and against uniform
polynomial-time deviations satisfies the following inequalities.
It suffices that each such deviation respect the bound up to its
own negligible additive error.
\begin{enumerate}
\item If $n\ge (7/2)\log r+5$, then $e=\Omega(r^{-4/5})$.
For every fixed $\alpha>2$, if $n\ge\alpha\log r$, then
$e=\Omega_\alpha(r^{-1+\eta_\alpha})$ for some $\eta_\alpha>0$.
\item If $n\ge r^\alpha$ for fixed $\alpha>0$, then
$e=\Omega_\alpha(r^{-1/2})$. If $n/\log r\to\infty$, then
$e\ge r^{-1/2-o(1)}$.
\end{enumerate}
In particular, a uniform guarantee $F(n)/r+\negl(\lambda)$
that covers the round counts in Corollary~\ref{prefactor}
requires $F(n)=\Omega(2^{2n/35})$.
\end{theorem}

Beimel, Haitner, Makriyannis and Omri~\cite[Theorem~5.1]{BHMO}
obtain $\Omega(1/(\sqrt r(\log r)^k))$ for the least positive $k$
such that $\binom nk\ge r(\log r)^{2k}$. At $n=\lceil r^\alpha\rceil$ for fixed $\alpha>0$ their
$k$ is bounded. Part 2 removes the logarithmic loss in this
broadcast model. At $n=o((\log r)^3)$ no such $k$ exists. Indeed,
putting $L=\log r$ gives
\[
 \max_k \binom nk L^{-2k}\le(1+L^{-2})^n
 \le \exp(n/L^2)=r^{o(1)}.
\]
In particular that hypothesis misses every constant multiple of $\log r$.

\paragraph{Proof idea.}
After each round consider what one group of parties would output if
everyone else stopped. Following~\cite[Definition~5.6]{BHMO}, we
couple these fallback outputs using the parties' actual random tapes.
We average over many possible groups obtained by including each of
$m$ extra parties independently. If no deviation produces much bias,
adding one possible survivor contracts a fractional moment of the
difference between two averages. This makes large changes unlikely.

We track two disjoint groups. At the beginning their errors in
predicting the common bit have expected product close to $1/4$.
At the end both errors vanish except on disagreement. We express the
drop as a sum of signed changes in one prediction times the other
prediction's error. We can sample a change using only the first
group's tapes. At that time the second prediction can be replaced by
one with an additional survivor, whose private tape the test never
uses. A bound on the bias of that survivor now controls the sum.
This separation of the choice of round from the evaluation of the
test is the reason two groups suffice.

\section{Observable deviations}

Let $b$ be a designated party's output in an honest execution.
Each tape is fixed in advance. Messages in a round depend on the
previous rounds and local state. A rushing coalition sees the current
honest broadcasts before sending its own. Pad all executions to $r$
rounds. For nonempty $S$, let $D_{S,t}$ be the bit output by the
least-indexed member of $S$ if parties outside $S$ fall silent after
$t$ completed rounds. This continuation uses the original tapes of
$S$ and the honest public prefix. In particular it can be computed
from those tapes and that prefix alone.

Let $\delta$ bound disagreement in honest execution and when all
members of $S$ are honest and the outsiders follow the protocol
until a fixed cutoff. We will specify which sets are needed. Set
$\nu=(r(1+\lambda))^{-3}$ and $\eps=e+r\delta+\nu$. We assume the
honest algorithms and public parameters are efficiently computable.
The deviations below choose their corrupted sets before execution.
We first take $e$ to bound the bias of each indicated algorithm.
Section~\ref{efficiency} reduces this list to a fixed number of
uniform algorithms, at cost $O(\nu)$ plus a negligible term.
Until the final comparisons we include both errors in $e$.
The selection error is inverse polynomial and is charged separately
from the negligible term. Since $r$ is polynomially bounded, this
does not change any of the stated rates.

\begin{lemma}\label{observable}
Fix $i\in S$. A coalition of all parties except $i$ may select
a round $\tau$ online using its tapes, independent coins and the
prospective honest broadcasts through that round. Let $f\in[-1,1]$
be a test computable from the same information. An unused stop
contributes zero. For $d\in\{0,1\}$,
\[
 \left|\E[(b-D_{S,\tau-d})f]\right|=O(\eps).
\]
Here and below the tests used in the computational statement are
efficient up to additive error $O(\nu)$ in expected absolute value.
\end{lemma}

\begin{proof}
First take both outputs at $i$. At the stop, silence the outsiders
of $S$ with probability $\max(f,0)$. For $d=1$ suppress their current
messages, and for $d=0$ finish this round before suppressing further
messages. Other corrupted parties follow the honest algorithm.
The coalition can compute its own prospective messages before
deciding. Its change in output probability has magnitude at most
$2e$, up to the sampling error. Subtract the analogous change for
$\max(-f,0)$. The two probabilities differ by $f$. Equivalently, a signed
weight $g_t$ in each round with $\sum_t|g_t|\le1$ can be used by
drawing one threshold in $(0,1]$ and stopping when the cumulative
absolute weight first reaches it. Take the sign of the selected
weight as the test.

Replacing the bit at $i$ by the designated output costs at most
$(r+1)\delta$ by a union bound over the honest execution and the
possible fixed cutoffs. This bound is applied before conditioning on
the selected round. It remains valid when the test uses tapes of
other members of $S$.
\end{proof}

The lemma also holds when $S$ is sampled before execution independently
of the honest tapes, with $i$ always included. The two deviations
sample $S$ internally. In this form the absolute value is taken
\emph{after} averaging over $S$. For each fixed cutoff, $\delta$
need only bound disagreement averaged over the same sampler.

\section{A fractional moment bound}

Fix rational $1<p<2$ and $0<\rho<1$. Write
$\phi(u)=\sgn(u)|u|^{p-1}$, with $\phi(0)=0$. Choose $C_p$ such that
\begin{equation}\label{scalar}
 |u+v|^p\le |u|^p+p\phi(u)v+C_p|v|^p,\qquad
 a=(1-\rho)^p+C_p\rho^p<1.
\end{equation}
For the first inequality $C_p=2^{2-p}$ suffices. On each half-line
the map $\phi$ is H\"older of order $p-1$ with constant one.
Across zero the constant $2^{2-p}$ follows by concavity.
Integrate $p(\phi(u+tv)-\phi(u))v$ from $0$ to $1$.

For disjoint sets $G,B$ with $G$ nonempty define
\[
 Z_t(G,B)=\E_I D_{G\cup I,t},
\]
where each label in $B$ belongs to $I$ independently with probability
$\rho$. This expectation is over the subset only. It leaves the
honest tapes fixed.

\begin{lemma}\label{moment}
Let $|B|=m$ and let $G,G'$ be nonempty and disjoint from $B$.
The sets $G$ and $G'$ may overlap. Suppose the stop $\tau$
uses the public transcript, independent coins and tapes outside
$G\cup G'\cup B$. For $d,d'\in\{0,1\}$ put
$Z=Z_{\tau-d}(G,B)-Z_{\tau-d'}(G',B)$, setting $Z=0$ on unused stops.
For fixed $p,\rho$ and polynomially bounded $2^m$,
\[
 \E|Z|^p\le W:=a^m+C\eps
\]
for a constant $C$ depending only on the parameters.
\end{lemma}

\begin{proof}
Choose $i\in B$ and split $Z=(1-\rho)Z_0+\rho Z_1$ according to
exclusion or inclusion of $i$. The value $Z_0$ is computable without
$i$'s tape. Every term of $Z_1$ includes $i$. In the expectation of
$\phi((1-\rho)Z_0) Z_1$, replace each output in the two included averages by
$b$ using Lemma~\ref{observable}. The coefficients have total absolute
weight two and the two copies of $b$ cancel. Hence the mixed
expectation is $O(\eps)$ in absolute value.

Apply~\eqref{scalar} to the split. The two child differences
have one fewer optional label. In the included child, add $i$
to both distinguished sets. The external stop remains valid.
A common bound $W_j$ for the moments at $j$ optional labels
therefore obeys $W_j\le aW_{j-1}+O(\eps)$, with $W_0=1$.
Sum the geometric series and increase $C$ so that $W\ge\eps$.
\end{proof}

\section{Stopping the product of two errors}

Take disjoint blocks $\{x\}\cup B_X$ and $\{y\}\cup B_Y$ of size
$m+1$ and a further party $z$. Write $X_t=Z_t(\{x\},B_X)$
and $Y_t=Z_t(\{y\},B_Y)$. The superscript $+$ adds $z$ to the
distinguished set. Put $P_t=(b-X_t)(b-Y_t)$.

\begin{lemma}\label{paths}
If $2m+3\le n$ and the hypotheses of Lemma~\ref{moment} hold, then
\[
 e\ge c r^{-p/2}-C'(a^m+r\delta+\nu)
\]
for positive constants depending only on $p,\rho,C_p$.
\end{lemma}

\begin{proof}
At time zero $X_0,Y_0$ are independent and both have mean
$1/2+O(\eps)$ by Lemma~\ref{observable} with constant test and
cutoff zero. Apply the lemma with $S=\{z\}$ at the same cutoff
and tests $X_0-1/2$ and $Y_0-1/2$. The singleton fallback is
independent of either test, so both
$\E[(b-1/2)(X_0-1/2)]$ and $\E[(b-1/2)(Y_0-1/2)]$ are $O(\eps)$.
Expanding the product and using $(b-1/2)^2=1/4$ gives
$\E P_0=1/4+O(\eps)$.

Write $\Delta X_t=X_t-X_{t-1}$, $A^X_t=\sum_{s=1}^t|\Delta X_s|$,
and similarly for $Y$. Set $H=\lfloor\sqrt r\rfloor+1$ and let $L$ be the
last index at which both variations are at most $H$. The condition
$t\le L$ is observable through round $t$. Applying
Lemma~\ref{moment} to consecutive times in the same block gives
$\E|\Delta X_t|,\E|\Delta Y_t|\le W^{1/p}$. Markov's inequality
therefore gives
\[
 \Pr[L<r]\le 2rW^{1/p}/H,\qquad
 \E|P_L|\le 2rW^{1/p}/H+\delta .
\]
For the second bound, all terminal fallbacks agree with $b$ when
the honest parties agree.

The exact identity
\begin{equation}\label{product}
 P_0-P_L=\sum_{t=1}^L
 \big((b-Y_{t-1})\Delta X_t+(b-X_t)\Delta Y_t\big)
\end{equation}
uses different offsets in the two terms. Sample a threshold uniformly
on $(0,H]$ independently of the tapes. Let $\tau$ be the first
round when $A^X_t$ reaches that threshold. Leave the stop unused
if there is no crossing. Select the round using $X$ alone. Only then
evaluate the test $f=\sgn(\Delta X_\tau)\ind_{\{\tau\le L\}}$.
For each fixed pair of paths, the thresholds selecting $t\le L$
form an interval of length $|\Delta X_t|$. Consequently
\begin{equation}\label{threshold}
 \E\sum_{t=1}^L (b-Y_{t-1})\Delta X_t
     =H\E[(b-Y_{\tau-1})f].
\end{equation}
For $\rho=u/v$ the endpoints lie on the grid $v^{-m}\mathbb Z$.
A uniform threshold from $1,\ldots,Hv^m$ divided by $v^m$ gives
exactly the same weights.

The selection of $\tau$ uses no tapes of the $Y$ block or of $z$.
Lemma~\ref{moment} therefore bounds the cost of replacing $Y_{\tau-1}$
by $Y^+_{\tau-1}$ in the expectation on the right by $W^{1/p}$,
before multiplication by $H$. This uses $|f|\le1$, even though
the indicator in $f$ uses both paths. The test itself uses no
tape of $z$. Every term of $Y^+$ contains $z$, so
Lemma~\ref{observable} at $i=z$ bounds the remaining expectation
by $O(\eps)$. The test never computes the additional survivor's
fallback.

For the other sum, sample a crossing of $Y$ alone, use $X^+$ and
take offset zero. Combining the estimates gives
\[
 \tfrac14\le O\big(\eps+\delta+(r/H)W^{1/p}
                     +H(\eps+W^{1/p})\big).
\]
For $W\le1$ the right side is $O(\sqrt r\,W^{1/p})$.
Hence $W\ge c' r^{-p/2}$, which also holds for $W>1$ after reducing
$c'$. Substitution proves the lemma.
\end{proof}

\subsection{Uniform computation}\label{efficiency}

The algorithm can evaluate an exact path using $O(r2^m)$
continuations. A moment recursion tree uses at most
$O((m+1)2^m)$ constituent replacements, since each level has
total subset count at most $2^m$. There are $O(r)$ roots.
More precisely, the two initial correlations, the initial means
and final replacements, and the moment tests give
$2+2^{m+1}(2+m(r+1))$ entries before taking signs.
Each round $t$ of a test reads at most $2^{m+1}(t+1)$ continuation
outputs. A threshold for the variation needs $O(\log r+m\log v)$ bits.

Write $p-1=a_0/b_0$ with positive integers $a_0,b_0$ and
$L_0=1/\nu$. Round $\phi(x)$ down to the nearest multiple of
$1/L_0$. For rational $x\in[-1,1]$ find the largest integer
$-L_0\le j\le L_0$ with $j/L_0\le\phi(x)$. After comparing signs,
this requires comparing $|j/L_0|^{b_0}$ with $|x|^{a_0}$, reversing
the comparison for two negative numbers. Use $j/L_0$. This
changes the test by at most $\nu$ and keeps it in $[-1,1]$.
Even a linear search has polynomial cost. The comparisons involve
only integers after clearing denominators. A signed test now uses
one finite threshold per sign. The common denominator $2Hv^mL_0$
suffices. In a moment test at a crossing, multiply the rounded
power by the length of the crossing interval divided by $H$.
That length depends only on the selecting path through the current
round. The indicator involving the other path enters only the final
replacement test.

To sample an index among $D$ choices, draw $\lfloor\log D\rfloor+1$
fair bits and reject values at least $D$. After $s$ unsuccessful
trials use a fixed index. The probability of this exceptional
event is at most $2^{-s}$. Taking $s=\lambda$ makes the total
effect negligible even over polynomially many draws.

To avoid advice identifying a good deviation, let $\mu_j$ be the
output probability for candidate $j$ in a list of size $M$.
Before the real execution simulate
$N_0=\ceil{(2M/\nu)^2}$ independent runs of each candidate
and compute the empirical probabilities $\widehat\mu_j$.
Let $h$ maximize these estimates, breaking ties by index.
For every $j$,
\[
 \mu_j-\mu_h\le 2\sum_{i=1}^M |\widehat\mu_i-\mu_i|.
\]
The expected right side is at most $2M/\sqrt{N_0}\le\nu$ by
the variance bound. The minimizing index gives the reverse
comparison. Two uniform algorithms therefore suffice. Each selects
its corrupted set before the real execution and uses fresh tapes
there. The maximum of their two negligible bias errors is negligible.
The simulations use the implemented, rounded algorithms.
In particular, comparing the implemented probabilities with the
finite threshold probabilities in this section costs only the
negligible rejection error. The rounding of the signed power
already enters the moment estimate.

Likewise, a uniform choice among $M'$ fixed-cutoff agreement
experiments has disagreement probability equal to their average.
Each individual probability is at most $M'$ times this average.
When $M'$ is polynomial this still gives negligible disagreement.
Sampling an index by capped rejection can be arranged to lose at
most $2^{-\lambda}$ in total variation.

\section{The logarithmic range}

For $\rho=1/2$ and $C_p=2^{2-p}$, $a$ tends to $1/2$ as
$p$ increases to two. Given $\alpha>2$, take
$p=1+(j+1)/(j+2)$ for a fixed integer $j\ge0$ large enough
that $a<2^{-2/\alpha}$. Fix an integer $b_0'\ge\max(3,\alpha)$.
Put
\[
 J=\lfloor\log r\rfloor+1,\qquad
 n'=\min(n,b_0'J),\qquad m=\lfloor(n'-3)/2\rfloor.
\]
Then $2m+3\le n$, $2^m\le(2r)^{b_0'}$ and $r^\alpha\le 2^{n'}$.
Since $2m\ge n'-4$, we have $ra^m\le2^{4/\alpha}\le4$.
Thus $a^m=o(r^{-p/2})$. This proves the claim with
$\eta_\alpha=1-p/2$.

For the explicit bound take $p=8/5$, $\rho=2/5$.
We first show that $C_p=31/25$ is admissible in~\eqref{scalar}.
By homogeneity and sign symmetry we can take $v=1$.
For $u\ge0$ the remainder is at most one by subadditivity of the
power $p-1$ and integration. With $u=-t$, $t\ge0$, it is
\[
 g(t)=|1-t|^p-t^p+pt^{p-1}.
\]
For $t\ge1$ concavity of the power $p-1$ gives $g'(t)\le0$.
For $1/2\le t<1$, $t^{p-1}+(1-t)^{p-1}\ge1>(p-1)t^{p-2}$,
so again $g'(t)\le0$. For $0<t\le1/2$,
\[
 \frac{g''(t)}{p(p-1)}=(1-t)^{p-2}-t^{p-2}+(p-2)t^{p-3}<0.
\]
The tangent at $1/6$ has negative slope since $(13/5)^5<5^3$.
Its intercept therefore bounds the maximum, including the
endpoint by continuity. This intercept is
\[
 \tfrac{11}{10}(5/6)^{3/5}+\tfrac{37}{50}(1/6)^{3/5}
 <\tfrac{11}{10}(0.897)+\tfrac{37}{50}(0.342)<31/25.
\]
It follows that
\[
 a=(3/5)^{8/5}+(31/25)(2/5)^{8/5}
 <0.4417+(31/25)(0.2309)<0.7284,\qquad a^{35}<2^{-16}.
\]
Now $m=\ceil{(7/4)\lfloor\log r\rfloor}$ gives $a^m=o(r^{-4/5})$ and
$2m+3\le (7/2)\log r+5$. Lemma~\ref{paths} proves part 1.

\begin{corollary}\label{prefactor}
Suppose a family has a common bias guarantee $F(n)/r+\negl(\lambda)$
for $n=\lfloor\log\lambda\rfloor$ and
$r=2^{\lfloor 2(n-5)/7\rfloor}$ for all sufficiently large $\lambda$.
Then $F(n)=\Omega(2^{2n/35})$.
\end{corollary}
\begin{proof}
The parameters satisfy the explicit bound of part 1 and
$2^n\le\lambda$. Multiplying by $r$ gives
$F(n)\ge c r^{1/5}-r\negl(\lambda)$. In particular take $\lambda=2^n$. This visits every sufficiently
large $n$, the round count is polynomial in $\lambda$, and
$r^{1/5}\ge 2^{2n/35}/2$.
\end{proof}

\section{Sampling when the number of parties grows}

We prove a uniform estimate for $r\ge2$, $J=\lfloor\log r\rfloor+1$ and
every integer $k\ge2$ with $8\cdot4^k J+3\le n$.
The constants and the polynomial time bound below are independent of $k$.
We claim
\begin{equation}\label{growing}
 e\ge c r^{-1/2-1/(2k)}-C(r\delta+\nu+r^{-2}).
\end{equation}
Put
\[
 p=1+1/k,\quad \rho=4^{-k},\quad m=4\cdot4^kJ,\quad
 C_p=2,\quad N=\ceil{(4/(\rho\nu))^2}.
\]
We have $C_p\rho^{p-1}=1/2$, so
$a\le1-\rho/2$, $a^m\le\exp(-2J)\le r^{-2}$ and $\rho/(1-a)\le2$.
The exact averages in the proof may have exponentially many terms.
We now construct tests that need only polynomially many samples.

\subsection{A sampled test for the exact moment}

We can evaluate the signed power directly at an estimate $u'$ of
$u$. For $1<p\le2$,
\begin{equation}\label{displaced}
 |u+v|^p\le |u|^p+p\phi(u')v+
           2\bigl(|u-u'|^p+|v|^p\bigr).
\end{equation}
Indeed, use~\eqref{scalar} at $u'$ with increment $u-u'+v$
and the sharper coefficient $2^{2-p}$. Convexity gives
$|u'|^p+p\phi(u')(u-u')\le|u|^p$. Bounding the power of the
increment by $2^{p-1}(|u-u'|^p+|v|^p)$ gives~\eqref{displaced}.
This avoids estimating a derivative near zero as $p$ tends to one.

Fix a use of Lemma~\ref{moment} with an efficiently selectable
external stop. Order the $m$ optional labels. For a membership
prefix $w$ of length $\ell$, let $Z_w$ denote the stopped difference
averaged over the remaining independent $\rho$-bits. Use zero at
an unused stop. Then $Z_w=(1-\rho)Z_{w0}+\rho Z_{w1}$.
Let $W_\ell=\E|Z_w|^p$, sampling the prefix bits independently
of the tapes and external stop with probabilities
\[
 q_0=(1-\rho)^p/a,\qquad q_1=2\rho^p/a.
\]
The suffix in $Z_w$ retains the original law.

Leave the next label $i$ honest. Before execution draw $w$, one
suffix for the included child and $N$ independent suffixes for the
omitted child. At the external stop, average the $N$ differences
omitting $i$ to obtain $\widehat Z_{w0}$. Conditional on the tapes,
prefix and stop, its expected absolute error is at most $1/\sqrt N$.
Indeed, each sample lies in $[-1,1]$ and the conditional variance
of their mean is at most $1/N$.

Use~\eqref{displaced} with $u=(1-\rho) Z_{w0}$,
$u'=(1-\rho)\widehat Z_{w0}$ and $v=\rho Z_{w1}$.
Since $|u-u'|\le2$, the expected error term
$2\E|u-u'|^p$ is at most $4/\sqrt N$. Thus
\begin{equation}\label{sample}
 W_\ell\le a W_{\ell+1}
   +p\rho\,\E[\phi(u') Z_{w1}]+4/\sqrt N .
\end{equation}
The test $\phi(u')$ uses no tape of $i$. In each of two applications
of Lemma~\ref{observable}, use the same prefix, test and stop.
Use the independent included suffix for the surviving set.
Its conditional mean gives the exact included child, and the two
copies of $b$ cancel. The mixed expectation in~\eqref{sample} is
therefore $O(\eps)$ in absolute value, including the effect of
rounding the test. No maximization over prefixes is needed.
Since $W_m\le1$ and $4/\sqrt N\le\rho\nu$, iteration gives
\[
 W_0\le a^m+O\big(\rho\eps/(1-a)\big)\le a^m+C\eps=:W.
\]
The factor $\rho$ multiplying the mixed expectation is essential
for an absolute constant.

\subsection{Sampling the paths}

Independently for each block, draw $N$ optional subsets with the
$\rho$ law and keep the same list throughout the execution. Use the
resulting empirical averages $\widehat X,\widehat Y$ in the
stopping rule. At any deterministic time each expected absolute
approximation error is at most $1/\sqrt N$. At the crossing selected
by $\widehat X$ alone, this estimate still holds for $\widehat Y$
at either offset. Conditional on the honest tapes and the crossing,
the $Y$ list is independent. The same argument applies with the
roles reversed.

Apply~\eqref{product} and~\eqref{threshold} to these paths with
grid spacing $1/N$. At zero, independence and the singleton test
again give expected product $1/4+O(\eps)$. The expected absolute
increments are at most $W^{1/p}+2/\sqrt N$ by the exact moment
estimate at deterministic times. At the crossing chosen by
$\widehat X$, first replace $\widehat Y$ by $Y$ and then $Y$ by
$Y^+$ at total cost at most $1/\sqrt N+W^{1/p}$ inside the
expectation. Use Lemma~\ref{observable} on a fresh subset containing
$z$ with the original empirical test. This test uses both lists
but no tape of $z$. The other term uses the opposite crossing
and offset zero. Consequently
\[
 \tfrac14\le C\sqrt r\,(W^{1/p}+\eps+1/\sqrt N)+C\delta .
\]
Since $1/\sqrt N\le\nu$, increasing $C$ in $W$ if needed gives
$W\ge c r^{-p/2}$ with an absolute $c>0$. This proves~\eqref{growing}.

Here $\rho^{-1}\le n$, $k=O(\log n)$ and $N$ is polynomial in
$n,r,\lambda$. The suffix probabilities are dyadic. Since $2\rho^p=\rho/2$,
round $q_1$ down on a grid of denominator $L_1=2m\,2^\lambda$.
Take the largest integer $0\le j\le L_1$ such that
\[
 j^k(1-\rho)^{k+1}\le (L_1-j)^k(\rho/2)^k .
\]
Then $j/L_1\le q_1<(j+1)/L_1$. The left side of the comparison
increases with $j$ and the right side decreases. Binary search takes
$O(\lambda+\log m)$ comparisons on integers of polynomial bit length.
Coupling the prefix draws changes the expectation of any payoff in
$[-1,1]$ by at most $2m/L_1=2^{-\lambda}$. This remains negligible
after summing over the agreement experiments.

For a signed test at a sampled crossing, let $w_t$ be the probability
of selecting round $t$ given the empirical selecting path. It is the
length of the threshold interval for $t$ divided by $H$. For a fixed
round use the point mass there. With $D=r/\nu$, round each positive
and negative part of $w_t\phi(u')$ down to a multiple of $1/D$.
For the positive part choose the largest $0\le j\le D$ with
\[
 j^k\le (D w_t)^k\max(u',0).
\]
For the negative part replace $u'$ by $-u'$. Round rational weights
in the same way by ordinary division. In each round at most one
part is positive. The total error in a signed correlation is at most
$r/D=\nu$. One uniform threshold per sign realizes these weights
online. The cumulative mass never exceeds one.

The two initial means, two initial correlations and two final
replacements give six entries. Each block and depth gives two
entries for each increment and two for the moment at a crossing.
Thus there are $6+4m(r+1)$ entries before taking signs. For each
entry use the sampled agreement experiment at each fixed cutoff.
The selection argument in Section~\ref{efficiency} applies to these
polynomial lists. We only use disagreement averaged over the
sampled subsets.

For $n\ge r^\alpha$ choose a fixed integer $q>2/\alpha$ and
$k=\lfloor\lfloor\log r\rfloor/q\rfloor+1$. Eventually $k\ge2$
and $8\cdot4^kJ+3\le n$ since $4^k\le4r^{2/q}$.
Also $r^{-1/(2k)}\ge2^{-q/2}$. For $n/\log r\to\infty$
every fixed $k$ eventually fits. This gives the bound with each
fixed exponent loss $\eta>0$ by taking $1/(2k)<\eta$.
In both cases the negligible errors and $O(r^{-2}+\nu)$
are of smaller order than the claimed lower bound.
This proves part 2 of Theorem~\ref{main}.

\section{Conclusion and Open Questions}

An exponential dependence on the party count is necessary for a
uniform inverse-round bias bound. For each fixed $\alpha>2$, the lower bound exceeds
Cleve's rate by a polynomial factor in $r$ when $n\ge\alpha\log r$. What is the optimal exponential rate of the prefactor? Can a
stronger lower bound reach the regime $r\ge 2^n$? For polynomially
many parties, can one match the inverse-square-root lower bound
with an upper bound independent of the party count?

\appendix
\clearpage
\section{Formal verification}

The Lean development uses Lean 4.36.0 and Mathlib. Names below
are relative to \texttt{Coin13}. A \texttt{Protocol} specifies deterministic
broadcast and output functions on private tapes and public histories.
The tapes are independent and uniform on arbitrary nonempty finite sets.
\texttt{FailStop.attack\_outR} identifies the honest output in an
interactive suppression strategy with the corresponding continuation.
\texttt{Protocol.thrMean\_eq\_attack} gives the threshold experiment.
The scalar inequalities use \texttt{Roots.scalar},
\texttt{scalarIneq\_two\_rpow} and \texttt{displacedIneq\_two}.

\paragraph{Security hypothesis.}
\texttt{Reduction.Pilot} takes bounded simulated payoffs with a common
expectation operator, independent repetitions and empirical maximizing
and minimizing indices. It assumes the upper and lower bias bounds
on their respective fresh runs. It also takes a bound $\xi$ on the
difference between each implemented and ideal expected payoff.
\texttt{Reduction.Pilot.bound} uses a budget
$e\ge e_0+2M/\sqrt{N_0}+\xi$, where $e_0$ bounds the selected runs.
For agreement, $\delta$ bounds the uniform mean of the fixed-cutoff
tests times their number. The two reductions
\texttt{Reduction.secure} and \texttt{Reduction.sampledSecure}
give security for the listed experiments.

\paragraph{Logarithmic range.}
\texttt{Protocol.effExps\_sound} checks access to the continuation
queries and \texttt{Protocol.effExps\_queries} bounds their count.
\texttt{Reduction.explicit} gives the $r^{-4/5}$ bound for
$7\lfloor\log r\rfloor+10\le2n$, sufficiently large $r$ and
$\delta\le1/8$. \texttt{Reduction.logarithmic} gives the other
exponents of part 1. The error budget in these inequalities is
$4e+(r+1)\delta+1/(2L_0)$.
On the sequence in Corollary~\ref{prefactor},
\texttt{Reduction.exponential} assumes
$e=F(n)/r+\eta(\lambda)+(1+\lambda)^{-3}$, with $\eta,\delta$
negligible and $L_0=(r(1+\lambda))^3$. It gives
$F(n)\ge 128^{-13/5}2^{2n/35}$ eventually.

\paragraph{Growing party count.}
In the namespace \texttt{Sampling}, \texttt{Fallback.Family.legit}
checks observability and the mass bound. \texttt{Bridge.observable}
handles the two rounded threshold attacks.
\texttt{Fallback.sampled\_moment} and
\texttt{Fallback.sampled\_capped\_product} include the errors of
empirical averaging. For $r\ge32768$, $k\ge1$,
$8\cdot4^kJ+3\le n$ and integer $L_0>0$,
\texttt{Reduction.finite} in \texttt{Coin13} gives
\[
  2^{-19} r^{-(1+1/k)/2}\le e+(r+1)\delta+1/L_0 .
\]
\texttt{Reduction.polynomial} and \texttt{Reduction.superlogarithmic}
give part 2 with the same error terms, the latter for each fixed
positive exponent loss.

\paragraph{Scope.}
The rounding rules are verified in \texttt{Grid.implements}
and \texttt{Sampling.Bridge.weighted}. The sampling estimates use
\texttt{Prefix.implementation} and \texttt{Uniform.capped}.
The paper proves that uniform polynomial-time algorithms implement
these experiments. This includes bit costs, combining the implementation
errors and applying computational security. Lean starts with the
finite security hypotheses above and imports no coin-flipping lower bound.

\begin{thebibliography}{9}
\bibitem{BHMO} Amos Beimel, Iftach Haitner, Nikolaos Makriyannis
and Eran Omri. \emph{Tighter Bounds on Multi-Party Coin Flipping
via Augmented Weak Martingales and Differentially Private Sampling}.
\href{https://arxiv.org/abs/2105.00743}{arXiv:2105.00743}, 2021.
\bibitem{Cleve} Richard Cleve. \emph{Limits on the Security of Coin
Flips When Half the Processors Are Faulty}.
\href{https://doi.org/10.1145/12130.12168}{STOC}, 1986, pp.~364--369.
\bibitem{Zhou} Yuwen Zhou. \emph{Cleve's Bound Is Tight: Optimally
Fair Coin Flipping for Every Fixed Number of Parties}.
\href{https://eprint.iacr.org/2026/2916}{Cryptology ePrint Archive,
Report 2026/2916}, 2026.
\end{thebibliography}
\end{document}